\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{proof:#1}\ignorespaces}
\newcommand{\route}[1]{\ref{#1}, \hyperref[proof:#1]{proof on p.~\pageref*{proof:#1}}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\law}{\mathcal L}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Spectral limits, determinants and torsion in cofinal towers of free groups}}
\title[Cofinal towers of free groups]{Spectral limits, determinants and torsion in cofinal towers of free groups}
\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 20F65, 46L54; Secondary 05C50, 58J52, 57Q10}
\keywords{free group, algebraic multiplicity, Brown measure, determinant approximation, analytic torsion, spectral reconstruction}
\begin{document}
\begin{abstract}
For the sum $S$ of the generators of a free group of rank at least two, every nonempty closed subset of $[0,1]$ occurs as the cluster set of the normalized algebraic multiplicity of zero along a cofinal normal chain. The kernel density tends to zero. A matrix polynomial $P(S)$ has convergent eigenvalue laws on every such chain exactly when $\det(zI-P(t))$ is independent of $t$.

The attainable laws contain a continuum joining the Brown measure to the point mass at zero. Every nonempty compact set of attainable laws is the exact cluster set on one chain. On these chains a prescribed sequence of integral quadratics recovers the spectral limit from logarithmic determinants. Every nonempty closed subset of a fixed nondegenerate interval occurs on the diagonal as the joint cluster set of normalized integral and analytic torsion on closed manifolds with fundamental group $F_d\times\mathbb Z$ in every odd dimension at least five. Either torsion in one such dimension suffices for reconstruction.
\end{abstract}
\maketitle

\section{Introduction}

Let $F_d=\langle a_1,\ldots,a_d\rangle$, $2\le d<\infty$, and let $Q$ be a finite quotient of order $q$. Write $R_{\bar a_j}$ for the right shift $e_x\mapsto e_{x\bar a_j}$ on $\C Q$. Set
\[
 S=a_1+\cdots+a_d,\qquad S_Q=\sum_{j=1}^d R_{\bar a_j},\qquad
 \beta(Q)=q^{-1}\operatorname{ord}_{z=0}\det(zI-S_Q).
\]
Thus $\beta$ counts the whole generalized zero eigenspace. For integers $m\ge2$ put
\[
 L_m(Q)=q^{-1}\log|\det(I-m S_Q)|.
\]
The determinant is one modulo $m$, so $L_m(Q)$ is finite and nonnegative. We say $Q'$ refines $Q$ if the quotient map to $Q$ factors through the one to $Q'$. A chain of refinements is cofinal if it eventually refines every finite quotient.

\begin{maintheorem}\label{mass}
Above any given finite quotient, the values of $\beta$ are dense in $[0,1]$. Every nonempty closed subset of $[0,1]$ is the cluster set of $\beta$ on a cofinal chain. Along every cofinal chain $\dim\ker S_Q/q\to0$.
\end{maintheorem}

Let $\Delta$ denote the Fuglede--Kadison determinant for the group trace. Put
\[
 \Lambda_m=\log\Delta_{F_d}(1-mS)
   =\log(m\sqrt d)+\frac{d-1}{2}\log\frac{d^2-d}{d^2-m^{-2}}>\log m .
\]
We evaluate it in Corollary~\ref{gap}.

\begin{maintheorem}\label{det}
For fixed $m\ge2$, the possible cluster sets of $L_m$ on cofinal chains are precisely the nonempty closed subsets of $[0,\Lambda_m]$. Above every given finite quotient the closure of the values contains this whole interval. One chain has cluster set $[0,1]$ for $\beta$ and $[0,\Lambda_m]$ for each $L_m$ simultaneously.
\end{maintheorem}

\begin{maintheorem}\label{normal}
On one cofinal normal chain the eigenvalue laws of $S_Q$ converge to the Brown law of $S$, and $L_m\to\Lambda_m$ for all $m\ge2$. On another such chain the even stages have these limits, while the odd stages give the point mass at zero and $L_m\to0$ for all $m$.
\end{maintheorem}

For a finite square matrix $B$ write $\nu_B$ for its eigenvalue probability measure, with algebraic multiplicities. Write $\mu_T$ for Brown measure with normalized trace. Consider
\[
 P(t)=U(t)/v(t),\qquad U\in M_r(\C[t]),\quad v\in\C[t],\qquad
 \ell=\max(\deg U,\deg v).
\]
Require $v$ to have no zero on $\operatorname{spec} S$ or on any $\operatorname{spec} S_Q$. It suffices that $v$ have no zero in $|t|\le d$. For $0\le b\le1$ put
\[
    a_{P,b}(z)=(1-b)\mu_{P(S)}(\{z\})+b\nu_{P(0)}(\{z\}).
\]
Let $h(Q)$ be the order of the cyclic quotient of $Q$ obtained by identifying all the $\bar a_j$.

\begin{maintheorem}\label{profile}
For every finite quotient and every $z\in\C$,
\begin{equation}\label{orbitbound}
 0\le\nu_{P(S_Q)}(\{z\})-a_{P,\beta(Q)}(z)
       \le (1-\beta(Q))\min\{1,r\ell/h(Q)\}.
\end{equation}
The bound is sharp. On every cofinal chain $h(Q)\to\infty$. Each weak subsequential limit $\sigma$ of $\nu_{S_Q}$ is rotation invariant, supported in $|t|\le\sqrt d$, and satisfies $\sigma(\{0\})=\lim\beta(Q)=:b$ along that subsequence. On it
\[
 \nu_{P(S_Q)}\ \longrightarrow\ \int\nu_{P(t)}\,d\sigma(t)
 \quad\text{weakly, with atom masses }a_{P,b}(z).
\]
For every sequence $b_n\in[0,1]$, $\epsilon_n\downarrow0$ positive and $R_n\uparrow\infty$ there is one cofinal chain $Q_n$ such that
\[
  \sup_{r\ell\le R_n}\ \sup_{z\in\C}
   \left|\nu_{P(S_{Q_n})}(\{z\})-a_{P,b_n}(z)\right|\le\epsilon_n .
\]
For each $P$ the following conditions are equivalent.
\begin{enumerate}
 \item The finite eigenvalue laws converge weakly along every cofinal chain.
 \item They equal $\mu_{P(S)}$ on every finite quotient.
 \item The characteristic polynomial $\det(zI-P(t))$ is independent of $t$.
\end{enumerate}
One cofinal chain witnesses failure of convergence for every $P$ violating the last condition.
\end{maintheorem}

For nonconstant scalar $p$ the profile is $b\,\mathbf1_{\{p(0)\}}$. Thus any nonempty closed $K\subset[0,1]$ occurs simultaneously for all such $p$ as the cluster set of the mass at $p(0)$.

Write $\mathcal A$ for the square integral matrix polynomials $A(t)$ of any size with $\det A(0)=\pm1$ and with no algebraic unit among the roots of $\det A(t)$. For instance $I+tB(t)$ belongs to $\mathcal A$ if all the coefficients of $B$ are divisible by a common prime. Set
\[
 L_A(Q)=q^{-1}\log|\det A(S_Q)|,\qquad
 \Phi_A(\sigma)=\int\log|\det A(t)|\,d\sigma(t).
\]
The free determinant uses ordinary matrix trace over the group trace. Write $\law$ for all weak limits of $\nu_{S_Q}$ along cofinal chains, and set
\[
       B_{a,b}(t)=1+2at-2bt^2,\qquad a,b\in\Z,\quad a\ge0,\quad b\ge1.
\]

\begin{maintheorem}\label{continuum}
The set $\law$ is compact and contains a compact connected subset $\mathcal C$ containing both $\mu_S$ and $\delta_0$. For any nonempty compact $K\subset\law$ one cofinal chain has exactly $K$ as its set of weak spectral limits and satisfies
\[
  \nu_{S_{Q_j}}\Rightarrow\sigma
   \quad\Longrightarrow\quad
  \beta(Q_j)\longrightarrow\sigma(\{0\}),\qquad
  L_A(Q_j)\longrightarrow\Phi_A(\sigma)\quad(A\in\mathcal A)
\]
on every convergent subsequence. On this chain a subsequence converges spectrally if and only if all $L_{B_{a,b}}$ converge on it. The limits determine the spectral law uniquely. For each $A\in\mathcal A$ the possible cluster sets of $L_A$ over cofinal chains are precisely the nonempty closed subsets of
$[0,\log\Delta A(S)]$.
\end{maintheorem}

Theorem~\ref{allnormal} gives the simultaneous version for complex weighted graphs. Each chain in the paper is a chain of kernels in the original free group, except when passing to a larger group or to the manifold application. On finite $p$-group quotients both extreme behaviours for the zero multiplicity are possible precisely when $p\mid d$.

The separate interval assertions in Theorem~\ref{det} allow different subsequences for the different tests. In fact $L_m\le(1-\beta)\log(1+md)$, so arbitrary joint prescriptions would be impossible.

\Needspace{12\baselineskip}
\tableofcontents

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Algebraic multiplicity & Every closed cluster set in the unit interval, Theorem~\route{mass}. Distinct spectral limits, Corollary~\route{spectra}.\\
Integral determinants & Scalar elements $1-mS$ and every closed cluster set in $[0,\Lambda_m]$, Theorem~\route{det}.\\
Rational images & Sharp atom bounds and convergence on every chain, Theorem~\route{profile}.\\
Joint limits & Reconstruction by quadratic determinants, Theorem~\route{continuum}. Independent choices on free factors, Corollary~\route{joint}.\\
Brown measure & Normal towers, Theorem~\route{normal}. Simultaneous convergence for graphs and path sums, Theorem~\route{allnormal}.\\
Phased determinants & Matching pairs, Lemma~\route{phase}. The covering tree, Proposition~\route{phasecover}.\\
Manifold covers & Analytic and integral torsion in all odd dimensions $n\ge5$, Theorem~\route{man} and Corollary~\route{multiman}.\\
Finite products & Annihilation for arbitrary permutations, Lemma~\route{kill}. Recovery of minors by paths, Lemma~\route{route}.\\
Other groups & Retracts and surface groups, Corollary~\route{ret}. Prime-power quotients, Proposition~\route{two}.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Comparison with earlier examples.}
Boschheidgen \cite[Questions (1)--(3)]{bosch} asks about existence of the algebraic zero-mass limit, its independence of the chain when it exists, and weak convergence to Brown measure. For $S$, Theorem~\ref{mass} allows nonconvergence and every prescribed limit, even under cofinality. Theorem~\ref{normal} gives both a chain converging to Brown measure and a cofinal subchain converging to $\delta_0$. His Heisenberg example gives different limits $p/(p+1)$ on different prime-power chains \cite[Theorem 1.2]{bosch}. Theorem~\ref{mass} gives all cluster sets for one fixed positive sum of free generators. In particular, even for a connected Cayley graph approaching the directed free tree locally, nearly every eigenvalue can be zero.

Kammeyer \cite[Theorems 2, 6, 8 and 14]{kam} disproved determinant approximation, obtained torsion consequences for finite complexes and constructed failure along every residual chain for a suitable group. Subsequent work includes prescriptions for families of determinants in large groups \cite{joint} and torsion limits on manifolds \cite{three,chen}. Chen \cite[discussion of references 49 and 50]{chen} compares joint prescriptions for pseudodeterminants and growth of homological torsion. We focus on the same scalar positive sum throughout, including its algebraic multiplicity, and on the mechanism that produces its spectra over arbitrary starting quotients. The manifold application keeps the fundamental group $F_d\times\Z$ fixed. The examples have nonaspherical bases.

There are two choices of order of limits. At a fixed phase order a word annihilating all columns has positive probability. A long product then vanishes on almost every character. At a large phase order one can approximate circle averages. The large girth of the underlying cover makes the logarithmic cost of cancellation sublinear, by Lemma~\ref{phase}. Between the extremes, disjoint paths close a product without losing a prescribed minor. This controls the jumps of the expected logarithmic growth.

\section{A zero product for arbitrary permutations}

Let $P_1,\ldots,P_d$ permute a finite set $X$. A step sends
\begin{equation}\label{step}
 e_x\longmapsto\sum_{j=1}^d \omega_{x,j}e_{P_j x},
 \qquad \omega_{x,j}\in\mu_M=\{z:z^M=1\}.
\end{equation}
Even coincident edges receive separate phases.

\begin{lemma}\label{kill}
There is a finite sequence of steps with sixth roots of unity whose product is the zero matrix.
\end{lemma}
\begin{proof}\proofmark{kill}
Two nonzero inputs of lengths $a\ge b$ can be rotated by sixth roots so their angle is within $\pi/6$ of opposition. Their sum has squared length at most $a^2+b^2-\sqrt3 ab<a^2$. If a nonzero answer is needed and cancellation was total, move one phase by $\pi/3$, leaving length $a$. Thus any nonempty list of nonzero inputs has a nonzero sum after rotation with length at most the largest input. With at least two entries one can also obtain strict decrease allowing zero, by keeping the partial sums nonzero up to the last addition.

Start with a vector in the Eisenstein lattice $\Z[e^{i\pi/3}]^X$. Choices at distinct outputs involve disjoint variables. For support $U$ the possible output set is $\bigcup_j P_j U$. While this is larger than $U$ in cardinality, fill it using the nonzero rule without increasing the maximum length. When the cardinalities agree, every output in the union receives all $d$ nonzero inputs. Apply the strict rule. In at most $|X|$ steps the squared maximum has dropped strictly, and it is an integer. Repeating kills the vector. Starting from the identity, apply this procedure to successive current columns. Once zero a column stays zero, giving the claimed product.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},x=1cm,y=1cm]
\begin{scope}[shift={(1.65,1.85)}]
\draw[black!50] (0,0) circle (1.34);
\fill[MidnightBlue!11] (1.34,0)--++(150:1.08) arc(150:210:1.08)--cycle;
\foreach \a in {150,210}{\draw[dashed,MidnightBlue] (1.34,0)--++(\a:1.08);}
\draw[->,thick] (0,0)--node[below,pos=.62]{$a$} (1.34,0);
\draw[->,BrickRed,very thick] (1.34,0)--node[above]{$b$}++(156:1.08) coordinate (v);
\draw[->,MidnightBlue,very thick] (0,0)--(v);
\fill (0,0) circle(1.2pt);
\node at (0,-1.84) {$|a+e^{i\theta}b|<a$};
\end{scope}
\begin{scope}[shift={(4.9,.6)}]
\foreach \i in {0,...,3}{\foreach \j in {0,1,2}{\draw[black!40,fill=white] (2.17*\i,1.17*\j) circle(2pt);}}
\foreach \i/\j in {0/0,1/0,1/1,2/0,2/1,2/2}{\fill[MidnightBlue] (2.17*\i,1.17*\j) circle(3pt);}
\foreach \i/\j in {0/0,1/0,1/1,2/0,2/1,2/2}{
 \pgfmathtruncatemacro{\k}{mod(\j+1,3)}
 \draw[->,MidnightBlue,shorten <=4pt,shorten >=4pt] (2.17*\i,1.17*\j)--(2.17*\i+2.17,1.17*\j);
 \draw[->,BrickRed,dashed,shorten <=4pt,shorten >=4pt] (2.17*\i,1.17*\j)--(2.17*\i+2.17,1.17*\k);}
\foreach \j in {0,1,2}{\node[anchor=west] at (6.66,1.17*\j) {$<a$};}
\foreach \i/\m in {0/1,1/2,2/3}{\node at (2.17*\i,-.59){$|U|=\m$};}
\node at (6.51,-.59){strict drop};
\end{scope}
\end{tikzpicture}
\caption{Left, the available sector of opposition for a shorter summand. Right, the identity and a three-cycle. Solid and dashed edges carry separate phases. Nonzero sums expand the support. Once each output has two inputs, every length drops below the previous maximum $a$.}
\label{fig:kill}
\end{figure}

\section{Finite quotients with independent phases}\label{sec:layers}

Fix $Q$. Let $C_L=\Z/L\Z$, $H=Q\times C_L$ and
\[
 V=(\Z/M\Z)^{H\times\{1,\ldots,d\}},\qquad D=V\rtimes H ,
\]
where $H$ translates the first coordinate on the left. Take the subgroup $Q'$ generated by
\[
 g_j=(\delta_{(1_H,j)},(\bar a_j,1)),\qquad 1\le j\le d.
\]
This is a quotient of $F_d$ refining $Q$. The right regular action on $\C D$ is a direct sum of copies on left cosets of $Q'$, so all normalized spectral statistics agree with those on $Q'$.

Right multiplication by $g_j$ sends $(v,h)$ to $(v+\delta_{(h,j)},h(\bar a_j,1))$. Fourier transformation in $v$ decomposes the sum of the actions into cyclic shifts through $L$ copies of $\C Q$. Over the uniform characters of $V$ their transitions $D_1,\ldots,D_L$ are independent copies of \eqref{step} with $P_j x=x\bar a_j$ and independent uniform phases in $\mu_M$. The average over characters is an identity for this one quotient.

For a square matrix $X$ of order $q$ let $n(X)$ count its nonzero eigenvalues with multiplicity and put
\[
 J(X)=\sum_i\log^+|\lambda_i(X)|,\qquad
 D_+(X)=\sum_i\log^+s_i(X)=\log\max_{0\le k\le q}\|\wedge^k X\|.
\]
Here $\log^+0=0$, the $s_i$ are singular values and $\wedge^0 X=1$. Thus $J\le D_+$ and $D_+$ is subadditive on products. Put $T_L=D_L\cdots D_1$, $T_0=I$.

\begin{lemma}\label{cyclic}
The quotient just constructed satisfies
\[
 1-\beta(Q')=\frac{\E n(T_L)}q,\qquad
 \frac{J(mS_{Q'})}{|Q'|}=\frac{\E J(m^L T_L)}{qL}.
\]
For each fixed multiple $M$ of six, $\Prob(T_L\ne0)$ decays exponentially in $L$. Consequently $\beta(Q')\to1$ and $L_m(Q')\to0$ for every fixed $m$.
\end{lemma}
\begin{proof}\proofmark{cyclic}
Eliminating the first $L-1$ blocks in the characteristic determinant of a cyclic shift gives $\det(z^L I-T_L)$ for $z\ne0$, hence identically. This gives both identities. The word of Lemma~\ref{kill} has positive probability in each disjoint block of its length. One occurrence makes $T_L=0$. Apply the bound for $L_m$ following Theorem~\ref{det}.
\end{proof}

\begin{lemma}\label{twist}
For any finite quotient $R$ there are refinements preserving $\beta(R)$ whose $L_m$ tend to $J(mS_R)/|R|$. Other refinements have $\beta$ tending to zero and $\liminf L_m\ge\log m$. Both constructions work with cyclic orders tending to infinity along any sequence.
\end{lemma}
\begin{proof}\proofmark{twist}
Take the image in $R\times C_N$ obtained by sending all generators to $1$ in $C_N$. As above we may average in the whole product, obtaining the matrices $\zeta S_R$ over $\zeta^N=1$. If just the first generator goes to $1$ and the others to zero, we obtain $\zeta R_{\bar a_1}+\sum_{j>1}R_{\bar a_j}$. Its determinant is a nonzero polynomial of degree $|R|$, so the zero mass is at most $|R|/N$.

In both cases the polynomial for $\det(I-mS(\zeta))$ is integral and reduces to one modulo each prime dividing $m$. It has no root on the unit circle. Indeed a unit root and its inverse would both be roots by conjugation. At a place above a prime dividing $m$, every root must have absolute value greater than one since the constant term is a unit and every other coefficient is divisible by that prime. This is impossible for a reciprocal pair. The normalized log determinants therefore converge by ordinary circle quadrature. Jensen's formula gives the first limit term by term. In the second case the leading coefficient has modulus $m^{|R|}$, giving the lower bound.
\end{proof}

\section{Closing paths without losing minors}

A long product can have large rank and only zero eigenvalues. To recover rank and volume growth we append a fixed number of independent steps. Each large minor of the product must occur without cancellation in a characteristic coefficient. The obstruction to routing arbitrary endpoints is the period of the directed graph.

Let $K$ be the normal closure in $Q$ of $\bar a_j\bar a_1^{-1}$, $1\le j\le d$. Put $p$ equal to a common multiple of the orders of the $\bar a_j$. The classes are the cosets of $K$. Each step advances all classes by the same element of the cyclic group $Q/K$, and a product of length a multiple of $p$ preserves the classes.

\begin{lemma}\label{route}
There is a fixed positive multiple $r$ of $p$ with the following property. Let $B$ be a product of $r$ steps with a different indeterminate on each edge at each time, and let $T$ preserve the classes. For any nonzero minor $\det T_{J,I}$ of size $k$, the polynomial
\[
 \tr\big(\wedge^k(BT)\big)
\]
has a coefficient equal to $\pm\det T_{J,I}$.
\end{lemma}
\begin{proof}\proofmark{route}
Think of the sites in $J$ as occupied. A move must send distinct occupied sites to distinct sites at the next time. We show that any occupied set with the same counts in each class can be reached.

Write $g_j=\bar a_j$ temporarily. In $p$ steps everybody can follow $g_1$ and return. Allow one site $x$ to take $g_j$ at the first step instead. Its new position after the $p$ steps is $xg_jg_1^{-1}$. If this site was vacant there is no collision, since after the first step all paths follow the same permutations. Precede this move by a common word $w$ and follow it by its inverse, realized by replacing a letter inverse by $p-1$ copies. We can therefore move a single occupant along
\[
 x\longmapsto x w g_j g_1^{-1} w^{-1}
\]
to a vacancy in a multiple of $p$ steps. Positive words suffice in a finite group.

For a fixed multiplier the sites form directed cycles. On each cycle the number of occupied-to-vacant adjacencies equals the number of vacant-to-occupied ones. Thus the directed graph of configurations for these moves has equal indegree and outdegree at every vertex. Its weak components are strongly connected, by summing the balance over a source component of the condensation. We can undo each move. The underlying undirected edges of all multipliers connect each class, by the definition of $K$. Edge transpositions in a connected graph generate all permutations, so occupied sets with equal class counts communicate. There are finitely many pairs. Pad the paths by common $p$-step returns to a single length $r$.

A nonzero minor of $T$ requires the same counts in $I$ and $J$. In
\[
 \tr\big(\wedge^k(BT)\big)
    =\sum_{I',J'}\det B_{I',J'}\det T_{J',I'}
\]
expand the first minor through all its layers by Cauchy--Binet. A routing from $J$ to $I$ gives one signed monomial. Its variables specify all times, starting sites and edge labels, hence the intermediate sets, the bijections and both endpoint sets. No other term uses that monomial.
\end{proof}

\begin{lemma}\label{compare}
Fix $Q,r$ and take the phases of $B$ independently uniform in $\mu_M$. For any fixed class-preserving $T$,
\[
 \Prob\{ n(BT)=\rank T\}\ge1-rq/M .
\]
For every $\delta>0$ there exist $C,M_0$, independent of $T$, such that for all $M\ge M_0$ and $m\ge1$, with probability at least $1-\delta$,
\begin{equation}\label{window}
 D_+(T)-C\le J(m^rBT)\le D_+(m^rBT)\le D_+(T)+qr\log(md).
\end{equation}
The two upper bounds hold deterministically.
\end{lemma}
\begin{proof}\proofmark{compare}
At $k=\rank T$ the trace polynomial is nonzero of degree $rk$. The polynomial zero bound on a product grid gives failure probability at most $rk/M$. This bound follows by induction on the number of variables, separating the leading coefficient in the last variable. A nonzero trace forces at least $k$ nonzero eigenvalues, and the rank bound gives the reverse inequality.

Now choose $k$ attaining $D_+(T)$. Some entry of $\wedge^k T$ has modulus at least $2^{-q}\exp D_+(T)$ by the matrix norm bound. The trace polynomial has a coefficient this large by Lemma~\ref{route}. In a fixed finite number of variables and bounded degree, every polynomial on the unit torus with largest coefficient one in modulus has modulus at least $\eta>0$ with probability at least $1-\delta$ on all sufficiently fine grids. Otherwise take grids of orders tending to infinity and coefficients converging to a nonzero polynomial. Convergence is uniform on the torus and the grid measures converge weakly to Haar measure. The limiting polynomial would vanish on a set of positive measure, impossible by induction and Fubini.

Finally $|\tr(\wedge^k X)|\le2^q\exp J(X)$ by expanding in eigenvalues. Scaling by $m^r$ increases the modulus of the trace, giving the lower bound with $C=2q\log2-\log\eta$. The upper bound uses $\|B\|\le d^r$.
\end{proof}

\section{Prescribing a limit set}

\begin{proof}[Proof of Theorem~\ref{mass}]\proofmark{mass}
For $L=0,r,2r,\ldots$ set $b_L=\E\rank(T_L)/q$. It decreases from one to zero for any fixed $M$ divisible by six. Each single layer has a nonzero determinant polynomial of degree $q$, since the edges of colour one give a permutation monomial. Thus $0\le b_L-b_{L+r}\le rq/M$. Appending $r$ independent layers and applying Lemma~\ref{compare} shows that the quotient at length $L+r$ satisfies
\[
 b_L-rq/M\le 1-\beta(Q')\le b_L .
\]
Taking $M$ large gives the density assertion.

Enumerate the finite quotient kernels. At stage $i$ intersect the preceding kernel with the next listed kernel and refine the resulting quotient to approximate a prescribed value within $1/i$. We may also include a cyclic quotient of increasing order to force strict refinement. Choose a sequence with the desired cluster set, for example by concatenating finer finite nets of the closed set. This gives the cofinal chain.

On any such chain all fixed $*$-moments of $S_Q$ converge to those of the sum of $d$ free Haar unitaries, since only trivial words eventually have nonzero regular trace. The Brown law of that sum has density \cite{hl,hh}
\begin{equation}\label{density}
 h_d(z)=\frac{d^2(d-1)}{\pi(d^2-|z|^2)^2}{\bf1}_{\{|z|\le\sqrt d\}}.
\end{equation}
In particular $\int\log|z|\, h_d(z)\,d^2z>-\infty$. By the Brown potential identity the limiting singular law has no atom at zero. Weak convergence of the singular laws on $[0,d]$ now gives the kernel assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{det}]\proofmark{det}
On a cofinal chain $0\le L_m$ by integrality and $\limsup L_m\le\Lambda_m$ by convergence of singular laws and truncation of the logarithm from below. For the reverse construction fix $m$ and put $a=\log(md)$. For positive multiples $L$ of $r$ and the phases of order $M$ from Section~\ref{sec:layers}, put
\[
 F_L=\frac{\E D_+(m^L T_L)}{qL},\qquad
 G_L=\frac{\E J(m^L T_L)}{qL}.
\]
Both are in $[0,a]$. At fixed $Q$ and fixed $M$ divisible by six they tend to zero by Lemma~\ref{cyclic}. Given $\epsilon>0$, first refine the prescribed $Q$ so that for every fixed $L$,
\begin{equation}\label{high}
 \liminf_{M\to\infty} F_L\ge\Lambda_m-\epsilon/2.
\end{equation}
We justify the uniform choice of $Q$ by Proposition~\ref{phasecover} below, which is independent of this theorem. Replace the phases by independent uniform circle variables. This gives the limits of both $F_L$ and $G_L$ by continuity. Let $U$ be the phased cyclic shift with transitions $D_j$. The continuous limit of $G_L$ is
\[
 (qL)^{-1}\E J(mU)=(qL)^{-1}\E\log|\det(I-mU)|
\]
by the cyclic determinant identity and a common rotation of all phases followed by Jensen's formula. The bipartite graph of $I-mU$ covers the two-vertex graph with one matching edge of weight one and $d$ edges of modulus $m$. Its girth is bounded below by the girth of the corresponding bipartite graph over $Q$, independently of $L$, since it covers that graph too. The latter girth tends to infinity under cofinal refinement. Contract the identity matching in the two-vertex graph. Each reduced nontrivial loop gives a nontrivial free word. This also identifies the tree logarithm with $\Lambda_m$. The identity matching may have fixed phases. Proposition~\ref{phasecover} thus gives the desired lower bound simultaneously for all $L$, since otherwise a contradicting sequence of covers would have girth tending to infinity. Use $F_L\ge G_L$.

The order in which the parameters are chosen matters. For any $\delta>0$, Lemma~\ref{compare} applied conditionally to $T=m^L T_L$ gives, simultaneously as bounds on expectations for all $M\ge M_0$,
\begin{equation}\label{stepbound}
 F_L-\delta a-\frac{C/q+ra}{L+r}
 \le G_{L+r}\le F_{L+r}\le F_L+\frac{ra}{L+r}.
\end{equation}
On the exceptional event use $D_+(T)\le qLa$ and $J\ge0$. Choose $\delta$ small, then $L_0$ a sufficiently large multiple of $r$, so that both errors are below $\epsilon$ for $L\ge L_0$. Finally choose $M$ divisible by six large enough that $F_{L_0}\ge\Lambda_m-\epsilon$ by \eqref{high}.

For $0<u\le\Lambda_m$ either $F_{L_0}$ is already within $\epsilon$ of $u$ or the first crossing from above comes within $\epsilon$ by \eqref{stepbound}. The endpoint zero follows by passage to large $L$. Applying \eqref{stepbound} once more approximates $u$ by $G_{L+r}$ within $2\epsilon$. Lemma~\ref{cyclic} realizes this last quantity as the normalized $J$ of a finite quotient and Lemma~\ref{twist} approximates it by $L_m$ of a refinement. This proves the density claim. The chain construction of Theorem~\ref{mass} works for these tests as well. Interleave countably many tasks by revisiting each of the first $i$ tests in round $i$ with a finite $1/i$-net for that test.
\end{proof}

\begin{corollary}\label{spectra}
On one cofinal chain the weak limits along subsequences of the eigenvalue measures of $S_Q$ include a measure assigning mass $b$ to zero for every $b\in[0,1]$. In particular one limit is $\delta_0$. This holds for simple directed Cayley graphs of indegree and outdegree $d$ with underlying undirected girth tending to infinity.
\end{corollary}
\begin{proof}\proofmark{spectra}
The product of the nonzero eigenvalues has modulus at least one, being up to sign a nonzero integral characteristic coefficient. Thus for $0<t<1$ the fraction in $0<|z|\le t$ is at most $\log d/\log(1/t)$. On the compact disk of radius $d$ take a weakly convergent subsequence for each limiting atom size in Theorem~\ref{mass}. Continuous cutoffs at zero and this estimate show that the atom size passes to the limit. Every fixed ball eventually has the free Cayley graph structure, by cofinality and residual finiteness.
\end{proof}

\begin{corollary}\label{gap}
With the group trace, the infinite logarithmic determinant is
\[
 \log\Delta_{F_d}(1-mS)
 =\log(m\sqrt d)+\frac{d-1}{2}\log\frac{d^2-d}{d^2-m^{-2}}>\log m .
\]
Thus the full interval of Theorem~\ref{det} extends strictly beyond $[0,\log m]$. The positive element $(1-mS)^*(1-mS)$ has twice the logarithmic values, both finite and infinite.
\end{corollary}
\begin{proof}\proofmark{gap}
The radial distribution function of \eqref{density} is $F(t)=(d-1)t^2/(d^2-t^2)$ up to $\sqrt d$. Angular averaging gives the integral of $\log^+(mt)$, hence $\int_{1/m}^{\sqrt d}(1-F(t))\,dt/t$, which evaluates as stated. The constant beyond $\log m$ is strictly larger than $\tfrac12\log(d(1-1/d)^{d-1})$, nonnegative by Bernoulli's inequality. Apply multiplicativity to the square.
\end{proof}

\begin{corollary}\label{ret}
The cluster assertions of Theorems~\ref{mass} and \ref{det} hold for the same elements in any finitely generated residually finite group admitting an epimorphism onto $F_d$, using any section. This includes closed orientable surface groups of genus at least $d$.
\end{corollary}
\begin{proof}\proofmark{ret}
Lifts of the free generators give a section. Given a finite quotient of the larger group, restrict to the section and refine its image as above. Take the diagonal image of the old quotient and the new one composed with the epimorphism. The image of the section is isomorphic to the new quotient, so the left coset argument gives the same normalized values. Enumerate the larger group's finite quotients. For a surface group send one member of every handle pair to the identity and map the others onto the free basis.
\end{proof}

\begin{proposition}\label{two}
Let $p$ be any prime. If $p\nmid d$ then $\beta=0$ on every finite $p$-group quotient. If $p\mid d$, one chain cofinal among finite $p$-group quotients satisfies
\[
 \liminf\beta=0,\quad\limsup\beta=1,\qquad
 \liminf L_m=0,\quad\limsup L_m=\Lambda_m\quad(m\ge2).
\]
One can take each successive index equal to $p$, keeping normality in $F_d$.
\end{proposition}
\begin{proof}\proofmark{two}
The augmentation ideal of $\F_p Q$ for a finite $p$-group is nilpotent. Indeed quotient by a central element $z$ of order $p$ and induct, using $(1-z)^p=0$ and the kernel ideal $(1-z)$. Augmentation $d$ prime to $p$ therefore gives a unit, so the integral determinant of $S_Q$ is nonzero modulo $p$.

Suppose $p\mid d$. We claim there is a word of length $|Q|$ with phases in $\mu_p$ whose product is zero. For the trivial group take $d/p$ copies of the full set of roots. In general take a central subgroup $Z$ of order $p$ and fix representatives $s(x)$ of $Q/Z$. Write
\[
 s(x)\bar a_j=z(x,j)s(x\bar a_j),\qquad z(x,j)\in Z .
\]
Use phases constant along the fibres of $Q\to Q/Z$. Every step preserves the character spaces of $Z$. In the basis $\sum_{z\in Z}\overline{\chi(z)}e_{zs(x)}$ of the $\chi$-space the multiplier on the edge $(x,j)$ acquires the extra factor $\chi(z(x,j))$. For a chosen $\chi$ lift the word for $Q/Z$ multiplying each phase by the inverse of this factor. The lifted product vanishes on that entire space. Concatenate one such word for each character. Previously annihilated spaces stay zero, and the length is $p|Q/Z|$.

Use the cyclic construction with $M=p$ and $L$ a large power of $p$. The disjoint blocks for this word give $p$-group quotients with $\beta$ close to one and $L_m$ close to zero. Alternate with Theorem~\ref{allnormal} for the original bouquet. That argument needs only increasing girth here. All phase orders and common twists may be powers of $p$.

For residual $p$-finiteness substitute $a_j\mapsto1+X_j$ in noncommuting series over $\F_p$. In a reduced product of powers $a_{j_i}^{n_i}$ the monomial
\[
                      \prod_i X_{j_i}^{p^{v_p(n_i)}}
\]
has nonzero coefficient. Each run uses the first nonconstant term, since omitting a syllable reduces the number of runs. Truncation above this degree gives a finite $p$-group of principal units. Cofinality among finite $p$-group quotients therefore gives increasing girth and the preceding upper limit bound.

Include the first $i$ multipliers and finite $p$-group tests at stage $i$. Refine consecutive stages by a normal series of index-$p$ steps. Indeed every nontrivial normal subgroup of a finite $p$-group contains a central subgroup of order $p$, by the class equation. The chosen subsequences survive.
\end{proof}

\begin{research}\label{question-1}
Which radial probability measures belong to $\law$? In particular, does it contain the entire segment $(1-t)\delta_0+t\mu_S$, $0\le t\le1$? A connected set joining its endpoints need not contain this segment.
\end{research}

\section{Independent phases on covers of large girth}\label{sec:good}

The same finite quotients that killed a product in Section~\ref{sec:layers} give the opposite limit when the phase order grows first. A single determinant has many terms. Its second moment counts matchings, and its fourth moment counts the ways to split the union of two matchings. Short cycles are the only source of a large multiplicity in this second count.

\begin{lemma}\label{phase}
Let $U$ be an $n$ by $n$ matrix supported on a simple bipartite graph of girth $g$ with $l$ edges and a perfect matching. On each edge put $a_e\zeta_e$ with $a_e>0$ and the $\zeta_e$ independent uniform on the unit circle. Set $P=\operatorname{per}((|U_{ij}|^2)_{ij})$. For an absolute $C$,
\[
 0\le \tfrac12\log P-\E\log|\det U|
 \le C\sqrt{l(1+n/g)},\qquad
 \operatorname{Var}\log|\det U|\le C l .
\]
Take $1/g=0$ for a forest.
\end{lemma}
\begin{proof}\proofmark{phase}
Write $Z=\det U$. Orthogonality of monomials gives $\E|Z|^2=P$. In $Z^2$, a monomial records doubled edges and disjoint alternating cycles. Each cycle allows two choices for its first matching. There are at most $2n/g$ cycles. Cauchy--Schwarz in each coefficient therefore gives
\[
 \E|Z|^4\le 2^{2n/g}P^2,\qquad
 \Prob\{|Z|^2\ge P/2\}\ge 2^{-2-2n/g}.
\]
The second assertion follows by bounding the second moment on the event by Cauchy--Schwarz.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \c/\n in {0/4,4.0/6}{
 \foreach \i in {1,...,\n}{
  \pgfmathtruncatemacro{\j}{mod(\i,\n)+1}
  \ifodd\i\draw[MidnightBlue,line width=1.5pt] (\c,0)++({360*\i/\n}:1) -- +({360*\i/\n+90+180/\n}:{2*sin(180/\n)});
  \else\draw[BrickRed,densely dashed,line width=1.25pt] (\c,0)++({360*\i/\n}:1) -- +({360*\i/\n+90+180/\n}:{2*sin(180/\n)});\fi}
 \foreach \i in {1,...,\n}{\ifodd\i\fill (\c,0)++({360*\i/\n}:1) circle(2.5pt);\else\draw[fill=white] (\c,0)++({360*\i/\n}:1) circle(2.5pt);\fi}
 \node at (\c,-1.43) {two choices};}
\draw[MidnightBlue,line width=1.3pt] (7.5,-.8)--(7.5,.8);
\draw[BrickRed,densely dashed,line width=1.3pt] (7.6,-.8)--(7.6,.8);
\fill (7.55,-.8) circle(2.5pt);\draw[fill=white] (7.55,.8) circle(2.5pt);
\node at (7.55,-1.43){one choice};
\node[align=center] at (10.7,0){one monomial\\[4pt]$2\cdot2\cdot1=4$\\[4pt]ordered pairs};
\end{tikzpicture}
\caption{A monomial of the squared determinant. Solid and dashed edges specify two matchings. Interchanging them along either cycle leaves the monomial fixed. A doubled edge belongs to both.}
\end{figure}

To turn this lower probability into a lower bound on the mean logarithm, expose the phases one at a time. For a fixed choice of the others the centred logarithm as a function of one phase has the law of $\log|1+r\zeta|$ for some $0\le r\le1$, since $Z$ is affine in that variable. The exceptional identically zero slices have measure zero by induction. The centring uses Jensen's formula. The logarithm is square integrable by induction as well. For a slice $A+B\zeta$ its mean is $\log\max(|A|,|B|)$, bounded above and bounded below by the logarithm of one nonzero coefficient polynomial. The centred part is at most $\log 2$ and has uniformly bounded second moment, by the Fourier coefficients $(-1)^{k+1}r^k/k$ of the cosine series, or by integrating the logarithmic singularity directly.

Each martingale difference for $\log|Z|$ is the average of these centred functions over the unexposed variables. Given the past it has mean zero, upper bound $\log2$ and second moment at most an absolute constant. Its conditional exponential moment at $0\le s\le1$ is at most $\exp(Cs^2)$ by Taylor's inequality on $(-\infty,\log2]$. Orthogonality gives the variance bound. Iteration gives $\E\exp(s(\log|Z|-\E\log|Z|))\le\exp(Cls^2)$. On the event above $\log|Z|\ge(\log P-\log2)/2$. Taking $s=\min(1,\sqrt{(1+n/g)/l})$ proves the estimate, since $l\ge n$. Jensen gives the other direction.
\end{proof}

Consider a fixed bipartite multigraph with $b$ vertices on each side, positive edge moduli $a_e$ and a perfect matching. A cover of degree $N$ replaces every edge by a bijection between fibres of size $N$. Let $H$ be the weighted adjacency operator on the universal covering trees, and $\nu_v$ its spectral measure at a lift of $v$. Put
\[
 \mathcal L=\frac1{2b}\sum_v\int\log|x|\,d\nu_v(x).
\]
This is the log determinant of the corresponding bipartite block with distinct free Haar generators on its edges, for the normalized trace. Indeed the self-adjoint dilation counts precisely the walks reducing to the empty walk. Phases on a tree can be removed by diagonal unitaries.

\begin{proposition}\label{phasecover}
On any sequence of these covers with girth tending to infinity, give the lifted edges independent uniform phases. For the resulting square block $U_N$,
\[
 (bN)^{-1}\log|\det U_N|\longrightarrow\mathcal L>-\infty
 \quad\text{in }L^2.
\]
One can fix the phases on any matching in advance.
\end{proposition}
\begin{proof}\proofmark{phasecover}
The empirical spectral measures of the self-adjoint dilations converge to $(2b)^{-1}\sum_v\nu_v$ uniformly in the phases, by counting fixed length walks and using bounded norms. Truncation of the logarithm from below gives the upper limit $\mathcal L$. A lifted perfect matching contributes $\exp(-O(N))$ or more to the permanent of squared moduli. Lemma~\ref{phase} therefore implies $\mathcal L>-\infty$.

For the reverse bound we use Gurvits's inequality \cite[Theorem 2.2]{gur}. For any fractional perfect matching $p$ of the base, lift $p$ to the cover. The support is simple for all large $N$. With $P_N$ the permanent of squared moduli,
\begin{equation}\label{gurv}
 \frac{\log P_N}{N}\ \ge\
 \sum_e\left(p_e\log a_e^2-p_e\log p_e+(1-p_e)\log(1-p_e)\right).
\end{equation}
Here $0\log0=0$. The sharp girth bound for the Bethe permanent is due to Dong and Jain \cite{dj}. We need the lower bound and identify its value directly from the tree.

For $t>0$ let $G_v=\int t/(t^2+x^2)\,d\nu_v(x)$. Write $h_{v,e}$ for the same quantity on deleting the incident edge $e$ at the root. Schur complementation at $it$ gives, with $w$ the other endpoint of the summation edge,
\[
 G_v^{-1}=t+\sum_{e\ni v}a_e^2h_{w,e},\qquad
 h_{v,e}^{-1}=G_v^{-1}-a_e^2h_{w,e}.
\]
For $e=vw$ define $p_e/(1-p_e)=a_e^2h_{v,e}h_{w,e}$. Then
\[
 G_v=(1-p_e)h_{v,e},\qquad p_e(1-p_e)=a_e^2G_vG_w,\qquad
 \sum_{e\ni v}p_e=1-tG_v.
\]
The tree logarithm has the identity
\begin{equation}\label{treeid}
 \frac12\sum_v\int\log(t^2+x^2)\,d\nu_v(x)
 =-\sum_v\log G_v+\sum_e\log(1-p_e).
\end{equation}
By the recursion the derivative of the first sum on the right is
\[
             \sum_v G_v+\sum_{e=vw}a_e^2(G_v h'_{w,e}+G_w h'_{v,e}).
\]
The derivative of the second sum cancels the edge terms. The difference between the two sides tends to zero at infinity.

Since the logarithm is integrable, $tG_v|\log t|\to0$. To see this, split the integral for $tG_v$ at $|x|=\sqrt t$. Inside use $|\log t|\le2|\log|x||$, and outside use $t^2/(t^2+x^2)\le t$. Also $ct\le G_v\le 1/t$ for small $t$. Every limit of $p(t)$ as $t\downarrow0$ is therefore a fractional perfect matching. The expression on the right of \eqref{gurv} at the intermediate $p(t)$ equals the right side of \eqref{treeid} plus $\sum_v tG_v\log G_v$, by substitution. Its limit is $2b\mathcal L$. Use a limiting matching in \eqref{gurv} and apply Lemma~\ref{phase} for the lower bound and the variance. Finally multiplying each row by a phase fixes its designated matching edge while leaving the other phases independent and uniform.
\end{proof}

\section{Brown measure on normal towers}\label{sec:normal}

We give the simultaneous form of Theorem~\ref{normal}. On a finite directed multigraph label the arrows by words $w_e$ in $F_d$, one per arrow, and give them complex weights. Use the matrix $A$ whose block from the tail to the head of $e$ includes its weight times the right shift by $w_e$. On reversing a path step use the inverse label. Require that in each connected component the map from the fundamental group of the underlying graph to $F_d$ given by path labels be injective. Equivalently, after making the labels of a spanning tree trivial by vertex changes of coordinates, the remaining labels freely generate their subgroup. Distinct free generators on all arrows suffice.

Choose nonempty visible vertices $V$ and internal vertices $H$, with
\[
 A=\begin{pmatrix}D&C\\B&T\end{pmatrix},\qquad X=D+C(I-T)^{-1}B.
\]
Allow $H$ empty, giving $X=A$. Assume the scalar matrix on $H$ obtained by summing absolute weights has spectral radius less than one. Then the inverse series converges in norm uniformly over all unitary substitutions, by the entrywise bound on block norms. Write $X_Q$ for the finite regular substitution. The Brown measure $\mu_X$ has logarithmic potential $\tau\log|zI-X|$, with the trace averaged over $V$.

\begin{maintheorem}\label{allnormal}
One cofinal normal chain works simultaneously for all these graphs, words and complex weights. On it the empirical eigenvalue measures of $X_Q$ converge weakly to $\mu_X$. The same chain gives $L_m(Q)\to\Lambda_m$ for every integer $m\ge2$.
\end{maintheorem}

\begin{proof}\proofmark{allnormal}
\emph{Independent phases on the original generators.}
Start with any cofinal sequence of quotients $Q$ and put independent uniform phases on all arrows $(x,j)$ from $x$ to $x\bar a_j$ of the Cayley graphs. Evaluate words by multiplying phases along the path, using the inverse on a reversed step. First we show that the expected empirical measures converge to the stated laws. It suffices to treat a connected graph, since block measures add with their trace weights.

Gauge along a spanning tree using the word matrices at the vertices. This is unitary conjugation and respects the visible and internal splitting. Write $w_1,\dots,w_s$ for the resulting free tuple, and $K$ for its subgroup. In the universal model this change preserves the trace, and on the subgroup the group trace is its own regular trace. In a finite quotient the operator now splits over left cosets of the image of $K$. On any one such coset, for all sufficiently fine quotients, the phases on its $s$ word permutations are jointly independent and uniform.

A finitely generated subgroup $K$ is a free factor in a finite-index subgroup $J$ of $F_d$. Indeed take the finite connected union of the based generator loops in the Schreier graph of $K$. Its fundamental group maps injectively with image $K$. For each colour complete the partial bijection on its vertices to a permutation. This gives a finite cover of the bouquet. The original connected subgraph gives a free factor by extending a spanning tree, proving the assertion. Take $Q=F_d/R$ with $R$ contained in the normal core of $J$. Regard the Cayley graph as a cover of the Schreier graph of $J$. Trivialize the phases on a spanning tree of the latter, lifted to all sheets. Conditional on those tree phases, the others are still independent uniform. Holonomies of the corresponding free basis of $J$ on the fibre $J/R$ are precisely these independent phased permutations.

Complete $w_1,\ldots,w_s$ to a basis of $J$. The basis change on the phase variables above $J/R$ is an automorphism of a torus. Each output phase is a monomial in the old phases, and the inverse word substitution inverts this map since reverse steps cancel. Thus it preserves Haar measure. Undoing a tree gauge at the basepoint has no effect if the gauge is chosen to be one there. Restricting to the image of $K$ yields the assertion. Left translation gives it on every coset. Independence between different cosets is unnecessary for expectation.

\emph{The logarithmic potential.}
On one coset the gauged graph now has independent phases on its non-tree arrows. This is equivalent for eigenvalues to independent phases on all arrows, since a vertex gauge along the tree removes the tree phases and preserves the conditional law of the others. For $z\ne0$ use the square pencil
\[
 U(z)=\begin{pmatrix}zI-D&-C\\-B&I-T\end{pmatrix}.
\]
The scalar diagonal entries form a perfect matching whose phases are fixed. Its bipartite graph is a cover of the corresponding finite pencil graph. Its girth tends to infinity. Contracting the diagonal matching is a homotopy equivalence onto the original graph. A reduced closed path in the bipartite base of positive length therefore has nonidentity word, which eventually has no fixed point in the regular quotient. Bounded length gives only finitely many such paths. Edges of zero weight may be omitted throughout. For a tree component the covering degree on a coset can be one and the same argument is exact, since the pencil graph is then a forest.

The self-adjoint dilation of the infinite pencil has the covering tree spectral measures in Proposition~\ref{phasecover}, by the same reduced-walk argument. Also $I-T$ has log determinant zero there and in the limit of the finite models. Indeed expand the logarithm in powers of $T$. Every fixed positive length closed directed path is reduced and eventually contributes zero trace, and the tail is uniformly summable. Schur elimination and multiplicativity of the Fuglede--Kadison determinant \cite{luck} thus give, writing $v=|V|$,
\[
 \lim_Q \E\frac{1}{v|Q|}\log|\det(zI-X_Q^{\rm ph})|
       =\tau\log|zI-X|,
\]
where the superscript denotes the initial continuous phases. This uses the ratio $(v+|H|)/v$ to pass from the pencil normalization to the visible normalization.

On each compact disk the expected potentials have uniformly bounded $L^2$ norm in $z$, by Jensen and the local square integrability of $\log|z-w|$ uniformly for $w$ in the common spectral disk. Thus convergence holds in $L^1_{\rm loc}$. Distributional Laplacians give the claimed convergence of the expected measures.

\emph{Replacing integration by regular quotients.}
Take the construction of Section~\ref{sec:layers} with $L=1$. Fourier decomposition realizes the average over independent phases in $\mu_M$ as the normalized regular law of a single refinement. This holds for all word substitutions and the inverse series, since the decomposition respects products and adjoints. At fixed $Q$, the empirical measure is continuous in the phases and weights by continuity of polynomial roots. In the bounded Lipschitz metric the finite averages therefore approach the circle averages uniformly on compact sets of weights. Exhaust the admissible weights by compact sets, for instance with weights bounded by $j$ and internal spectral radius at most $1-1/j$. There are only countably many labelled graphs and choices of visible vertices.

At stage $i$, first refine the previous quotient by intersecting kernels with the next enumerated finite quotient. Include a cyclic order large enough for strict refinement. Choose $M$ so large that the discretization error is below $1/i$ on the first $i$ compact tests. This gives one cofinal normal sequence with the required eigenvalue limits. To include the logarithms, append at that same stage a common cyclic twist as in Lemma~\ref{twist}, accurate within $1/i$ for $2\le m\le i$. The twist rotates each word by a scalar and hence only changes the arguments of its weights. The continuous phase average is invariant under these changes since all arrow phases can be made independent on each coset. For each fixed graph the coset argument applies from some stage onward. The uniform discretization estimate then still holds after averaging over the twist. Before twisting, normalized $J(mS_Q)$ tends to $\Lambda_m$ by weak convergence and continuity of $\log^+(m|z|)$, using the rotation invariance of \eqref{density}. This proves the logarithmic assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{normal}]\proofmark{normal}
Use a bouquet labelled by the original generators in Theorem~\ref{allnormal}. For the second chain alternate its construction with Lemma~\ref{cyclic}, imposing the next finite quotient before each stage. At the latter stages take the zero mass within $1/i$ of one. Then the eigenvalue measures tend to $\delta_0$ and $L_m\to0$ there for all fixed $m$, by the bound in the introduction. The two subsequences exhaust the sequence.
\end{proof}

\section{Simultaneous atom profiles}
\begin{proof}[Proof of Theorem~\ref{profile}]\proofmark{profile}
For a finite matrix $B$ with $v(B)$ invertible, triangularize $B$ before evaluating $P$. We obtain the first of the identities
\begin{equation}\label{matrixpush}
 \nu_{P(B)}=\int \nu_{P(t)}\,d\nu_B(t),\qquad
 \mu_{P(S)}=\int \nu_{P(t)}\,d\mu_S(t).
\end{equation}
For the second, fix $z$ and apply Smith reduction over $\C[t]$ to $zv(t)I-U(t)$. After substitution of $S$, elementary additions have determinant one by triangularity, and constant units contribute their absolute values. Factor the diagonal polynomials and use multiplicativity and the Brown potential identity for $S$. Subtracting $r\log\Delta v(S)$ gives
\[
 \frac1r\log\Delta(zI-P(S))
       =\frac1r\int\log|\det(zI-P(t))|\,d\mu_S(t).
\]
A zero diagonal polynomial gives $-\infty$ on both sides. Taking the distributional Laplacian proves \eqref{matrixpush}.

Let $m_z(t)$ count $z$ as an eigenvalue of $P(t)$, and put $k_z=\min_{v(t)\ne0} m_z(t)$. The coefficient of $w^{k_z}$ in $\det((z+w)v(t)I-U(t))$ is a nonzero polynomial of degree at most $r\ell$. Hence $m_z(t)=k_z$ outside at most $r\ell$ points of the domain. By \eqref{density},
\[
                         r\mu_{P(S)}(\{z\})=k_z .
\]
Write $h=h(Q)$, $\zeta=e^{2\pi i/h}$, and let $\chi:Q\to\mu_h$ send each $\bar a_j$ to $\zeta$. The diagonal map $De_x=\chi(x)e_x$ satisfies $DS_QD^{-1}=\zeta S_Q$. On each nonzero orbit the mean of $m_z/r$ exceeds $k_z/r$ by at most $\min(1,r\ell/h)$. The contribution at zero is exactly $\beta(Q)m_z(0)/r$. This proves \eqref{orbitbound}.

For equality take $Q$ cyclic of order $h$ with all generators equal to its generator. Its spectrum is $d\mu_h$ with equal masses. Set $P(t)e_i=f_i(t)e_{i+1}$ with indices modulo $r$. Choose nonzero polynomials of degrees at most $\ell$ whose product vanishes at $\min(h,r\ell)$ distinct points of $d\mu_h$ and nowhere else. Then $\det(zI-P(t))=z^r-\prod_i f_i(t)$ and the upper bound is attained at $z=0$.

Every cofinal chain eventually maps onto every prescribed common cyclic quotient. Thus each limit $\sigma$ is invariant under every root of unity and hence under all rotations. Schur triangularization gives, for every $k\ge1$,
\[
 \int |t|^{2k}\,d\sigma(t)\le
 \lim_{Q}q^{-1}\operatorname{Tr}((S_Q^k)^*S_Q^k)=d^k
\]
along the subsequence, since the $d^k$ positive words are distinct. This proves the radius bound. The disk is in $\operatorname{spec} S$ by \eqref{density}. The estimate in Corollary~\ref{spectra} gives convergence of the zero masses. The map $t\mapsto\nu_{P(t)}$ is weakly continuous away from the finitely many poles by continuity of roots. For bounded continuous tests its discontinuities are therefore $\sigma$-null. Only $t=0$ can carry mass among the exceptional parameters for $m_z$, which proves the atom formula for the limit.

At step $n$ impose the next finite quotient and the preceding kernel, then refine to $|\beta(Q)-b_n|<\epsilon_n/2$ by Theorem~\ref{mass}. Add a common cyclic quotient of order $M>2R_n/\epsilon_n$ by Lemma~\ref{twist}. This preserves $\beta$ and makes $h\ge M$.

If the characteristic polynomial is constant in $t$, both integrands in \eqref{matrixpush} are constant. Conversely on the alternating chain of Theorem~\ref{normal} the limits are $\mu_{P(S)}$ and $\nu_{P(0)}$. Equality forces $\sum_z k_z=r$. Then $\prod_{k_\lambda>0}(z-\lambda)^{k_\lambda}$ divides the monic degree-$r$ characteristic polynomial at every regular parameter, so they coincide.
\end{proof}

\begin{corollary}\label{joint}
Let $F=F_{d_1}*\cdots*F_{d_s}*H$ be free of finite rank, $d_i\ge2$, and let $S_i$ be the generator sum in the $i$th factor. Every nonempty closed subset of $[0,1]^s$ occurs as the joint cluster set of the zero masses on a cofinal normal chain of $F$. Along the same chain \eqref{orbitbound} holds in each factor for all its rational matrix functions.
\end{corollary}
\begin{proof}\proofmark{joint}
Given $F\to Q$ and targets $b_i$, refine the image of $F_{d_i}$ to a quotient $R_i$ with zero mass within $\epsilon$ of $b_i$. Take the diagonal image in $Q\times\prod_i R_i$, extending each map to $R_i$ trivially on the other factors. The image of $F_{d_i}$ is the graph of $R_i\to Q$, hence isomorphic to $R_i$. The regular action restricts to copies of its regular action. Now prescribe successively finer nets of the closed set while imposing successive finite quotients. Each restricted chain is cofinal since each factor is a retract.
\end{proof}

\section{Connected families of spectral limits}

\begin{proof}[Proof of Theorem~\ref{continuum}]\proofmark{continuum}
For $s>0$ put
\[
 f_s(\sigma)=\int\log^+(s|t|)\,d\sigma(t),\qquad
 \widehat\nu_Q=\int_0^{2\pi}(t\mapsto e^{i\theta}t)_*\nu_{S_Q}\,\frac{d\theta}{2\pi}.
\]
Use the weak topology on radial probabilities on $|t|\le d$. The functions $f_s$ with $s$ positive rational determine this topology. Indeed they are continuous and separate points, since
\[
 \partial_{x+} f_{e^x}(\sigma)=\sigma\{|t|\ge e^{-x}\}.
\]
The assertion follows by compactness. Also $x\mapsto f_{e^x}(\sigma)$ is $1$-Lipschitz.

\emph{Small steps in finitely many coordinates.}
Fix a finite set $E$ of positive rational numbers, a tolerance $\epsilon>0$ and a starting quotient. We construct a finite list of refinements whose radial laws start within $\epsilon$ of $\mu_S$ and end within $\epsilon$ of $\delta_0$ in all the $f_s$, $s\in E$, with successive changes below $\epsilon$ in these coordinates. The refinements need not refine one another.

Choose an intermediate quotient $Q$ of sufficiently large girth. Use the cyclic construction of Section~\ref{sec:layers}, writing $Q_{L,M}$ for the quotient with $L$ layers and phase order $M$. For $L$ a positive multiple of the routing length $r$ set
\[
 F_L(s)=\frac{\E D_+(s^LT_L)}{qL},\qquad
 G_L(s)= f_s(\widehat\nu_{Q_{L,M}})=\frac{\E J(s^LT_L)}{qL}.
\]
The equality follows from the cyclic characteristic polynomial. For every fixed $L$, the limit of $G_L(s)$ as $M\to\infty$ is within $\epsilon/3$ of $f_s(\mu_S)$ for every $s\in E$. In fact the circle average is the expected normalized log determinant of $I-sU$ for the phased cyclic shift $U$, by Jensen's formula. Proposition~\ref{phasecover} applies with edge moduli $1,s$ and the free value is $f_s(\mu_S)$ by rotation invariance. The girth lower bound in the proof of \eqref{high} is independent of $L$, so the same $Q$ works for every $L$.

Choose $a=1+\max_{s\in E}|\log s|+\log d$ and $0<\eta<\epsilon/4$. For this $Q$, all sufficiently large $M$ and all sufficiently large multiples $L$ of $r$, we claim
\[
 F_L(s)-\eta\le G_{L+r}(s)\le F_{L+r}(s)
                     \le F_L(s)+\eta\qquad(s\in E).
\]
Indeed apply Lemma~\ref{compare} with multiplier one to $s^LT_L$. The additional scalar $s^r$ changes $J$ by at most $qr|\log s|$. The exceptional event loses at most $\delta qLa$ in expectation. Subadditivity gives the upper bound. After division the errors are bounded by
$\delta a+(C/q+2ra)/(L+r)$. Choose $\delta$, then the lower bounds on $M,L$, in that order. Applying the inequalities also at $L-r$ gives
\[
 0\le F_L(s)-G_L(s)\le2\eta,\qquad
 -\eta\le G_{L+r}(s)-G_L(s)\le3\eta .
\]
Fix such an initial $L$ and then $M$ divisible by six so large that the initial $G_L(s)$ are within $\epsilon$ of the free values. Keep $M$ fixed. As $L$ increases through multiples of $r$, Lemma~\ref{cyclic} gives $G_L(s)\to0$ simultaneously. Stop at a common final index.

\emph{Passage to a compact connected set.}
Exhaust the positive rationals by increasing finite sets, let $\epsilon\downarrow0$, and require the starting quotient at step $n$ to refine the first $n$ finite quotients. Regard each list as a finite compact set. In a compatible metric its largest successive distance tends to zero by compactness and separation by the coordinates. Extract a Hausdorff limit $\mathcal C$ of these sets. It contains both endpoints. If two disjoint nonempty compact sets partitioned $\mathcal C$, their small disjoint neighbourhoods would contain the whole list and each meet it for all sufficiently late lists. A step would then have to cross a fixed positive distance. Thus $\mathcal C$ is connected. Each of its points can be approximated arbitrarily closely above \emph{any} prescribed quotient. In particular each is supported in $|t|\le\sqrt d$ by the moment estimate in Theorem~\ref{profile}.

\emph{All attainable laws.}
In the compact space of radial laws on $|t|\le d$ we have
\[
 \law=\bigcap_{Q_0}\overline{\{\widehat\nu_Q:Q\text{ refines }Q_0\}}.
\]
Indeed every cofinal limit is radial by Theorem~\ref{profile}, and averaging over rotations is continuous. Conversely a point of this intersection can be approximated to within $1/n$ above the previous quotient and the $n$th finite quotient. By Lemma~\ref{twist} a further common cyclic refinement makes the unaveraged law this close to its rotation average, preserving that average. This gives the reverse inclusion, compactness and $\mathcal C\subset\law$.

\emph{Simultaneous logarithms.}
Write $p(t)=\det A(t)=p(0)\prod_{\alpha}(1-t/\alpha)$, listing roots with multiplicity. For each root $\alpha$, $\alpha^{-1}$ is an algebraic integer. If a finite eigenvalue $\lambda$ of $S_Q$ had $|\lambda|=|\alpha|$, then
\[
 (\alpha^{-1}\overline{\alpha}^{-1})\,(\lambda\bar\lambda)=1 .
\]
All four factors are algebraic integers. This would make $\alpha$ a unit, contrary to the hypothesis. Thus $p(e^{i\theta}S_Q)$ is invertible for every $\theta$. For the common cyclic refinement $Q'$ of order parameter $N$ in Lemma~\ref{twist},
\[
 \nu_{S_{Q'}}\Rightarrow\widehat\nu_Q,\qquad
 \widehat\nu_{Q'}=\widehat\nu_Q,\qquad
 L_A(Q')\longrightarrow \Phi_A(\widehat\nu_Q)
                 =\sum_{\alpha} f_{1/|\alpha|}(\widehat\nu_Q).
\]
Indeed triangularization gives $\det A(S_Q)=\det p(S_Q)$, so the last assertion is ordinary circle quadrature followed by Jensen's formula. The same sum formula holds on every radial law by angular integration, even on a circle through a root, since the logarithmic singularity is integrable. Hence $\Phi_A$ is continuous there. Smith reduction as in \eqref{matrixpush} gives $\Phi_A(\mu_S)=\log\Delta A(S)$.

Take a sequence in $K$ with cluster set $K$. At stage $n$ approximate its $n$th member to within $1/n$ by a radial law above the previous quotient and the $n$th finite quotient. Apply the common cyclic refinement to within $1/n$ in weak distance from that radial law and within $1/n$ in the displayed logarithmic limits for the first $n$ members of the countable class $\mathcal A$. The limit assertions follow by continuity and Corollary~\ref{spectra}.

\emph{Reconstruction by quadratics.}
For $x>0$, let $b\to\infty$ and $a=\lfloor bx\rfloor$. The two roots of $B_{a,b}$ are $u_b,-v_b$, where
\[
 u_b=\frac{a+\sqrt{a^2+2b}}{2b}\longrightarrow x,\qquad
 v_b=(2bu_b)^{-1}.
\]
Put $m_b=\max(1,\lfloor 2b^2u_b^2\rfloor)$. Jensen's formula gives
\[
 \Phi_{B_{a,b}}(\sigma)-\tfrac12\Phi_{B_{0,m_b}}(\sigma)
    = f_{1/u_b}(\sigma)+f_{2bu_b}(\sigma)-f_{\sqrt{2m_b}}(\sigma)
       \longrightarrow f_{1/x}(\sigma).
\]
Indeed $2bu_b/\sqrt{2m_b}\to1$ and the logarithmic Lipschitz bound is uniform in $\sigma$. The right derivatives at the start of the proof recover all radial tails and hence the law. If the quadratic determinants converge along a subsequence of the constructed chain, all spectral limits there consequently agree. Compactness gives convergence.

Finally $L_A$ is nonnegative by integrality on every quotient. Truncating the logarithm below in the converging singular laws gives $\limsup L_A\le\log\Delta A(S)$ on every cofinal chain. The connected image $\Phi_A(\mathcal C)$ contains zero and this upper endpoint, and is contained in this interval by the preceding bounds. Take the inverse image in $\mathcal C$ of any prescribed nonempty closed subset of the interval.
\end{proof}

\begin{corollary}\label{thinprobes}
One can fix a computable sequence of integers $a_b\ge0$, independent of the chain and of $d$, so that on every chain constructed in Theorem~\ref{continuum} it suffices to test the single quadratic $B_{a_b,b}$ for each $b$. Even the tail of the resulting list of limits determines the radial law.
\end{corollary}
\begin{proof}
Set $a_b=0$ at squares. At the nonsquares let $x_b$ run through the positive rationals, each infinitely often, and put $a_b=\lfloor bx_b\rfloor$. Fix rational $x>0$ and restrict to nonsquares with $x_b=x$. With $u_b$ as above choose
\[
 m_b=\max\{1,\lfloor\sqrt2\,b u_b\rfloor^2\}.
\]
Then $m_b$ is square and $2bu_b/\sqrt{2m_b}\to1$. For every radial probability $\sigma$ supported in the disk of radius $d$,
\[
 \left|\Phi_{B_{a_b,b}}(\sigma)-\tfrac12\Phi_{B_{0,m_b}}(\sigma)
                 -f_{1/x}(\sigma)\right|
 \le |\log(u_b/x)|+\left|\log\frac{2bu_b}{\sqrt{2m_b}}\right|\to0 .
\]
Both indices tend to infinity. Thus even discrepancies tending to zero in the list of limits force equality of all $f_{1/x}$, and hence equality of the laws. Compactness gives the convergence test.
\end{proof}

\section{Analytic torsion of finite covers}

For a closed Riemannian manifold $Y$ use the additive analytic torsion $\rho_{\rm an}$ with the sign convention of L\"uck \cite{torsion}, and put
\[
 \rho_{\Z}(Y)=\sum_j(-1)^j\log|\operatorname{Tor} H_j(Y;\Z)|.
\]
In this convention a circle of length $a$ has analytic torsion $\log a$. The approximation question in \cite[Conjecture 3.23]{survey} asks for the infinite analytic torsion as a limit over the tower. We give a family where even existence of the limit fails. Kammeyer \cite[discussion following Theorem 6]{kam} pointed out the role of signs under duality in realizing a differential on a manifold.

\begin{maintheorem}\label{man}
For every odd $n\ge5$, $d\ge2$ and $m\ge2$ there is a closed connected orientable smooth $n$-manifold $Y$ with $\pi_1Y=F_d\times\Z$ and weakly $L^2$-acyclic universal cover of determinant class such that the following holds. Given any nonempty closed $C\subset[0,2\Lambda_m]$, there exists a cofinal normal tower of connected covers $Y_i$ of degrees $h_i$ for which
\[
 \left(\frac{\rho_{\Z}(Y_i)}{h_i},
       \frac{\rho_{\rm an}(Y_i)}{h_i}\right)
 \quad\text{has cluster set}\quad \{(t,t):t\in C\}.
\]
The same tower works for every metric pulled back from $Y$.
\end{maintheorem}

\begin{proof}\proofmark{man}
\emph{The two added handles.}
Begin with the product of a circle and an orientable $n$-dimensional handlebody with one zero-handle and $d$ one-handles, chosen as a thickening of a bouquet in $\R^n$. This parallelizable manifold retracts to $B_0=S^1\times\bigvee^d S^1$. Add a two-handle on a small unknotted circle in a boundary ball with the product framing, giving a spine $B_0\vee S^2$. Choose the framing so the stable tangent framing extends, using the disk in the ball. Equivalently the added summand is the boundary connected sum with $S^2\times D^{n-1}$, which is stably parallelizable.

The second homotopy group is the free group-ring module on the added sphere by passage to the universal cover. Represent $(1-mS)[S^2]$ by a sphere in the boundary. This is possible since the dual handles have indices at least $n-1$, and general position gives an embedding in dimension $n\ge5$. Its normal bundle is stably trivial and of rank at least three, hence trivial by the clutching classification over $S^2$. Attach a three-handle along it to obtain $W$. Let $Y=\partial W$. Dual handles for $(W,Y)$ have indices at least $n-2\ge3$, so $Y$ is connected and induces an isomorphism on fundamental groups.

The cellular chains of the universal spine are the chains of $B_0$ plus one block $1-mS$ from dimension three to two. Indeed the attaching map is a sum of translates of the new sphere joined by paths. With the opposite module convention the finite matrix is transposed, with the same determinant. The $B_0$ complex is weakly $L^2$-acyclic by the circle factor, and the block is injective with dense image by Corollary~\ref{gap}. Duality for the relative complex and weak exactness for the pair give weak $L^2$-acyclicity of the boundary. The group is residually finite, so the cellular complexes are of determinant class \cite{luck,survey}. The manifold is nonaspherical. For example the universal spine has nonzero $H_2$ since the augmentation $1-md$ is not a unit, and $\pi_2(Y)\to\pi_2(W)$ is onto by the dual indices.

\emph{Integral homology.}
Use the product cover corresponding to $\ker(F_d\to Q)\times k\Z$, of degree $qk$, and denote the covers by $W_{Q,k},Y_{Q,k}$. Write $W',Y'$ for these two spaces. The base spine lifts to a circle times a graph. The added block occurs $k$ times and has nonzero determinant. Thus $H_j(W';\Z)$ is zero above degree two, has free ranks independent of $k$ for fixed $Q$, and has torsion only in degree two, of order
\[
 |A|=|\det(I-mS_Q)|^k .
\]
Here $A$ denotes that finite torsion group. Poincar\'e--Lefschetz duality and the integral universal coefficient theorem give short exact sequences
\[
 0\longrightarrow H^{n-j}(W';\Z)\longrightarrow H_j(Y';\Z)
   \longrightarrow H_j(W';\Z)\longrightarrow0 .
\]
Indeed the maps $H_j(W')\to H_j(W',Y')$ vanish since for $j\le2$ the relative term is cohomology in degree at least four. The torsion contributions occur at $j=2,n-3$, both even. For $n=5$ the two contributions coincide in degree two, where the kernel is finite of order $|A|$. Every lift of a torsion class through a finite kernel is torsion. Thus in all cases
\begin{equation}\label{homo}
 \frac{\rho_{\Z}(Y_{Q,k})}{qk}=2 L_m(Q).
\end{equation}
All Betti numbers of $Y_{Q,k}$ are independent of $k$ at fixed $Q$.

\emph{Regulators.}
For a closed manifold $Z$ let $R_j(Z)$ be the covolume of the free integral cohomology lattice in harmonic cohomology, with the $L^2$ norm. Cheeger--M\"uller and change of homology bases \cite[Example 2.13, Section 4 and Theorem 5.4]{torsion} give
\[
 |\rho_{\rm an}(Z)-\rho_{\Z}(Z)|\le\sum_j|\log R_j(Z)|.
\]
The bound also follows directly by taking integral bases in the cellular torsion, then changing to harmonic orthonormal bases. The homology and cohomology lattice covolumes are reciprocal.

Pullback from $Y_{Q,1}$ is an isomorphism on real cohomology by transfer and equality of ranks. It multiplies harmonic norms by $\sqrt k$. Its image in the free lattice has index at most $k^{b_j}$, since transfer composed with pullback is $k$ and pullback is a real isomorphism. Thus
\[
 k^{-b_j/2}R_j(Y_{Q,1})\le R_j(Y_{Q,k})
 \le k^{b_j/2}R_j(Y_{Q,1}).
\]
For any one base metric the logarithmic error is $O_Q(1+\log k)$. Choose a cofinal chain $Q_i$ realizing $C/2$ by Theorem~\ref{det}. After fixing $Q_i$, choose $k_i$ divisible by $i!$ and the preceding $k_{i-1}$, large enough that the normalized error is below $1/i$ and $\sum_j b_j/(|Q_i|k_i)<1/i$. The products are cofinal, since every finite-index normal subgroup contains the product of its intersections with the two factors.

For any other base metric the form norms on all covers are uniformly comparable in each degree. The cohomology norms are the infima over closed representatives, so the same comparison holds there. The change in each log covolume is $O(b_j)$ with constant independent of the cover. The chosen tower therefore works for all base metrics. Now use \eqref{homo}.
\end{proof}

\begin{corollary}\label{multiman}
For each odd $n\ge5$ and each $A\in\mathcal A$ there is such a manifold $Y_{n,A}$ with fundamental group $F_d\times\Z$. For every nonempty compact $K\subset\law$ a \emph{single} cofinal chain of this group gives joint cluster set
\[
 \left\{\big(2\Phi_A(\sigma),2\Phi_A(\sigma)\big)_{n,A}:\ \sigma\in K\right\}
\]
for the normalized integral and analytic torsions of all these manifolds in the product topology. The parametrization is a homeomorphism even after retaining only one of the two torsions, one odd dimension $n\ge5$ and the manifolds for $B_{a,b}$. In particular, for each manifold every nonempty closed subset of $[0,2\log\Delta A(S)]$ occurs on the diagonal.
\end{corollary}
\begin{proof}\proofmark{multiman}
For a matrix of order $u$, attach $u$ two-handles in disjoint balls. The resulting $\pi_2$ is free over the group ring on the new spheres. Attach $u$ three-handles along representatives of the columns of $A(S)$, choosing the module convention giving that boundary matrix. The same general position argument makes the spheres pairwise disjoint since $2+2<n$. The block has finite free logarithm by Theorem~\ref{continuum}, and is invertible on each finite quotient. Thus the pair sequence and regulator bounds above give, for the product subgroups,
\[
 \frac{\rho_\Z(Y_{n,A;Q,k})}{qk}=2L_A(Q),\qquad
 |\rho_{\rm an}-\rho_\Z|\le C_{n,A,Q}(1+\log k).
\]
The manifolds cannot be aspherical since $F_d\times\Z$ has a two-dimensional classifying space, whereas each oriented manifold has nonzero top homology.

Take the chain $Q_i$ from Theorem~\ref{continuum} for $K$. Enumerate the pairs $(n,A)$ and choose $k_i$ with the preceding divisibilities and both normalized error bounds below $1/i$ for the first $i$ pairs, fixing one metric per manifold. The comparison of metrics above gives the limits for all metrics. Every subsequence has a further subsequence with spectral limit in $K$, and every point of $K$ occurs. This proves both inclusions. The indicated projection is continuous and injective by the quadratic reconstruction in Theorem~\ref{continuum}, hence a homeomorphism onto its image by compactness.
\end{proof}

\begin{research}\label{question-2}
Can a closed aspherical manifold have a nondegenerate interval of subsequential limits of normalized integral torsion along one cofinal normal tower? In the construction above the added cells encode a polynomial without changing the fundamental group. Asphericity removes this freedom.
\end{research}

\par\Needspace{7\baselineskip}

\end{document}